\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,positioning}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{keytheorems}
\definecolor{elA}{RGB}{46,94,170}   %
\definecolor{elK}{RGB}{222,120,24}  %
\definecolor{elD}{RGB}{18,140,126}  %
\definecolor{elM}{RGB}{176,32,64}   %
\definecolor{elG}{RGB}{90,90,90}    %

\newkeytheorem{theorem}[name=Theorem,numberwithin=section]
\newkeytheorem{proposition}[name=Proposition,numberlike=theorem]
\newkeytheorem{lemma}[name=Lemma,numberlike=theorem]
\newkeytheorem{definition}[name=Definition,numberlike=theorem,style=definition]
\newkeytheorem{remark}[name=Remark,numberlike=theorem,style=remark]

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\Mer}{Mer}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\supp}{supp}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dbar}{\bar\partial}          %
\newcommand{\dadj}{\dbar^{*}_{P}}         %
\newcommand{\Lap}{\Delta}                 %
\newcommand{\trimbar}[3]{\mkern#1mu\overline{\mkern-#1mu#3\mkern-#2mu}\mkern#2mu}
\newcommand{\pa}{\operatorname{pa}}       %

\title[Measurable holomorphic functions]{Measurable holomorphic functions\\on the hyperbolic disk}
\DeclareRobustCommand{\producedby}{{\normalfont\small\itshape Produced by AI under the direction of}\vadjust{\vskip 5pt}}
\author[Konstantin Slutsky]{\producedby\\ Konstantin Slutsky}
\address{Department of Mathematics, Iowa State University, 396 Carver Hall,
411 Morrill Road, Ames, IA 50011, USA}
\email{kslutsky@iastate.edu}
\date{}

\begin{document}
\begin{abstract}
Benjamin Weiss showed that every free probability-measure-preserving
action of the complex plane admits a nonconstant measurable entire
function: a measurable function on the space whose restriction to almost
every orbit is entire and nonconstant. He asked whether actions of $\mathrm{SL}(2,\R)$
admit measurable functions that are holomorphic on the hyperbolic planes
associated with the orbits. We show that all essentially free actions do. Let $G$ be
the group of holomorphic automorphisms of the unit disk. Every
essentially free probability-measure-preserving action of $G$ is
isomorphic to the action of $G$ by precomposition on the space of
holomorphic functions on the disk, equipped with a suitable invariant
probability measure. Since $G$ is not amenable, orbits cannot be
exhausted in a measurable way by compatible bounded pieces, which is how
such functions are constructed for the plane. Instead, we solve
$\bar\partial$-equations on the whole space by H\"ormander's
$L^2$-method, with weights built from a one-ended forest on a cross
section of the action.
\end{abstract}

\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{Use of AI.}
The statements, proofs and text of this paper were produced by frontier AI
models of OpenAI, Anthropic and Google, accessed through Codex, Claude Code
and Antigravity.
Konstantin Slutsky organized and edited this work and claims no mathematical
contributions.
\end{minipage}}
\endgroup
\end{center}

\section{Introduction}\label{sec:intro}

Let $\D$ be the unit disk, and let $G=\Aut(\D)\cong\mathrm{PSU}(1,1)$ be
the group of its holomorphic automorphisms. It acts on the Polish space
$\Hol(\D)$ of holomorphic functions on $\D$ by $g\cdot f=f\circ g^{-1}$.
Which probability-measure-preserving actions of $G$ can be found inside
this one? In other words, given such an action on $(X,\mu)$, are there an
invariant conull Borel set $X_0\subseteq X$ and a Borel map
$\Phi\colon X_0\to\Hol(\D)$ that is injective and
\emph{equivariant}, that is,
\[
 \Phi(gx)=\Phi(x)\circ g^{-1}\qquad\text{for all }g\in G\text{ and }x\in X_0\,?
\]
For a given action, even the existence of an equivariant map with
nonconstant values is not obvious. Benjamin Weiss~\cite{W} asked about it
in the paper that started the study of measurable entire functions. The main result of this paper is that all
essentially free actions, that is, those in which almost every point has a
trivial stabilizer, can be realized in this way.

\getkeytheorem{main}

An injective Borel map is an isomorphism onto its image. So, up to a null
set, $(X,\mu)$ is the action of $G$ on $\Hol(\D)$ with the invariant
probability measure $\Phi_*\mu$.

The theorem has a well-known predecessor. Answering a
question of George Mackey about invariant probability measures on the
space of entire functions, Weiss~\cite{W} showed that every free
probability-measure-preserving action of the additive group $\C$ admits
an equivariant map to nonconstant entire functions. In the same paper he
proposed to look at actions of $\mathrm{SL}(2,\R)$. In the quotient by
$\mathrm{SO}(2)$, the image of each free $\mathrm{SL}(2,\R)$-orbit is a copy
of the upper half-plane. Weiss asked whether there are measurable functions
on this quotient that are holomorphic on these half-planes. He pointed out
that a different method is needed, because $\mathrm{SL}(2,\R)$ is far from
amenable, and that the answer may depend on the action. \Cref{thm:main}
answers his question for essentially free actions. Indeed, functions on the
quotient by $\mathrm{SO}(2)$ are invariant under $-1$, so they are functions on
$X/\{\pm1\}$. The group $\mathrm{SL}(2,\R)/\{\pm1\}\cong G$ acts on this space, in an
essentially free way if the action of $\mathrm{SL}(2,\R)$ on $X$ is
essentially free, and the functions in question are the functions $x\mapsto\Phi(x)(0)$ for
equivariant maps $\Phi$ (\cref{lem:dictionary}).

For actions that are not free, the answer does depend on the action. A
nontrivial $G$-invariant probability measure on $\Hol(\D)$ was constructed
by Buhovsky, see~\cite{IK}. It comes from the action of $G$ on the unit
tangent bundle of a hyperbolic surface of finite area with at least one
puncture. If the surface is compact, then all equivariant maps have
constant values, by the maximum principle. \Cref{prop:induced} extends this
observation to some actions with stabilizers of infinite covolume.

Several other results are related to the theorem of Weiss. Tsirelson~\cite{T}
found the same phenomenon for stationary random vector fields: on the
plane, the divergence of such a field can be equal to $1$ everywhere. The
possible growth of measurable entire functions was studied by Buhovsky,
Gl\"ucksam, Logunov and Sodin~\cite{BGLS} and by Gl\"ucksam~\cite{G}.
Gl\"ucksam and
Weiss~\cite{GW} recently extended Weiss's theorem to $\C^n$ and to functions
with dense orbits under translations, and Duckworth and
Slutsky~\cite[Corollary~4.4]{DS} showed that for $\C^n$ the map can be
made injective. A
version for all free Borel actions of $\C$ is given
in~\cite[Theorem~5.5]{SSW}, together with equivariant versions of the
theorems of Weierstrass and Mittag-Leffler and of the solution of the
$\dbar$-equation~\cite[Theorems~5.3, 5.8 and~5.13]{SSW}; see also~\cite{SSWp}. For the
disk, Ivrii and Kreitner~\cite[Theorem~1.1]{IK} characterized the possible
growth of functions that are typical for a nontrivial invariant measure
on $\Hol(\D)$. In a topological
setting, meromorphic functions on compact laminations by Riemann surfaces,
and in particular the question when they separate points, were studied by
Ghys~\cite[Section~7]{Gh} and Deroin~\cite{De}.

The constructions for $\C$ and $\C^n$ exhaust orbits by compatible
bounded regions. One solves the problem on small regions, corrects the
solution on the larger regions that contain them, and passes to the
limit. This uses amenability of the group, and $G$ is not amenable. The
orbit equivalence relation of a free probability-measure-preserving
action of $G$, restricted to a cross section, is not
amenable~\cite[Proposition~4.3]{KPV}, hence not hyperfinite on any conull
set~\cite{CFW}, so it admits no such exhaustion.

We therefore look for a construction that makes no choices on individual
orbits. Think of the points of one orbit as observers placed in a
hyperbolic plane. An equivariant map $\Phi$ is the same as a single
function $H(x)=\Phi(x)(0)$ on $X$ that is holomorphic along orbits, and
each observer reports this function in its own coordinates. To construct
$H$, we start with a smooth function $A$ and correct it by a solution of
the equation $\dbar u=\dbar A$ along orbits. We solve this equation by the
$L^2$-method of Andreotti--Vesentini~\cite{AV} and
H\"ormander~\cite{H65},~\cite[Chapter~IV]{H}, in one weighted $L^2$-space
over the whole of $(X,\mu)$.
The invariance of $\mu$ is exactly the integration by parts that the
method needs, and the Riesz representation theorem replaces all choices.
Both ingredients have precedents. Buhovsky, Gl\"ucksam, Logunov and
Sodin~\cite{BGLS} used H\"ormander's theorem on $\C$ to construct
measurable entire functions of almost minimal growth. $L^2$-estimates for
the $\dbar$-operator along the leaves, with integration over the whole
space, were obtained by Ohsawa and Sibony~\cite{OS} on compact Levi flat
manifolds and by Berndtsson and Sibony~\cite{BSi} on certain positive
closed and harmonic currents. Forn\ae ss and Wold~\cite{FW} solved the
$\dbar$-equation on compact hyperbolic laminations, for sections of a
power of a positive line bundle. In our setting there is no positive line bundle to start
with, and the main task is to construct the weight.

The weight cannot be omitted. As for entire
functions~\cite[Theorem~3]{BGLS}, the function $H$ has heavy tails
whenever the set of $x$ for which $\Phi(x)$ is a nonconstant holomorphic
function has positive measure.
Indeed, even $\log(1+\abs{H}^2)$ fails to be integrable
(\cref{prop:liouville}). In particular, $H$ is not square integrable.

This approach leads to an interpolation theorem, in which poles are
allowed as well. Let $\Mer(\D)$ be the space of meromorphic functions on
$\D$ with the action of $G$ by precomposition. Its Borel structure is
generated by the evaluations at points of $\D$, which take values in the
Riemann sphere. Let $K$ be the stabilizer of $0$ in $G$, and let
$\C[w,w^{-1}]$ be the space of Laurent polynomials, with the Borel structure
generated by the coefficients. We call a
$K$-invariant Borel set $S\subseteq X$ \emph{orbitwise discrete} if for
every $x\in X$ the set $\{g0:g^{-1}x\in S\}$ is closed and discrete in
$\D$.

\getkeytheorem{interpolation}

Thus $p(x)$ prescribes the principal part of $\Phi(x)$ at $0$, as in the theorem of
Mittag-Leffler, and also the first terms of the regular part. On
$S\cap X_0$ the condition on $p$ is necessary up to terms of order $m(x)$, since
$\Phi(kx)=\Phi(x)\circ k^{-1}$. It says that the prescribed expansion is the
same for observers that differ only by a rotation. By the same method we
solve the equation $\dbar u=\alpha$ along orbits for every smooth
right-hand side (\cref{prop:solve}).

H\"ormander's method requires a weight $e^{-P}$ whose potential $P$ has a
large Laplacian along every orbit. On a single disk one can take a
multiple of $-\log(1-\abs z^2)$, but this function depends on the choice
of a centre. To build $P$ without a centre, we place a radial bump at
every point of a cross section. Each bump has a negative core, because
its total charge is zero. We pass the negative charge on to a larger bump
nearby, then to an even larger one, and so on to infinity. The bookkeeping
is done by a one-ended forest on the cross section. Conley, Gaboriau, Marks
and Tucker-Drob~\cite{CGMT} showed that such forests exist for
probability-measure-preserving graphs of at least quadratic growth. We
carry out their argument for the cross section. It uses only that
a hyperbolic disk of radius $r$ has area at least $\pi r^2$, so the method
applies to actions of $\C$ too (\cref{rem:plane}). Pushing the negative part of the Laplacian to
infinity along a chain of bumps is a known idea. This is how
Demailly~\cite{D} and Napier and Ramachandran~\cite{NR} construct the
strictly subharmonic exhaustion functions of Greene and Wu~\cite{GrW} on
noncompact Riemannian manifolds. The forest makes it possible to choose
the chains on all orbits in a measurable way.

\Cref{sec:calculus} describes calculus along orbits.
\Cref{sec:dbar} solves the $\dbar$-equation, \cref{sec:potential}
constructs the potential, and \cref{sec:interpolation} combines them to
prove \cref{thm:interpolation} and \cref{prop:solve}. In \cref{sec:injectivity} we deduce
\cref{thm:main} by two applications of the interpolation theorem.
Following a strategy of~\cite{DS}, we construct functions whose multiple zeros are exactly the points of the
cross section, and store in the Taylor coefficients at these zeros all
the information needed to recover $x$.

\subsection*{Acknowledgment}
Konstantin Slutsky thanks Mikhail Sodin and Aron Wennman for numerous helpful
discussions on the topics of this paper, especially regarding
$\dbar$-equations and H\"ormander's $L^2$-method.

\section{Calculus along orbits}\label{sec:calculus}

This section sets up the language of the paper: coordinates on orbits,
the operators $\partial$ and $\dbar$ on functions on $X$, and two
integral identities that express the invariance of $\mu$. It ends with two
situations in which all equivariant maps have constant values. Throughout the
paper, $G$ acts in a Borel way on a standard probability
space $(X,\mu)$ and preserves $\mu$, and we pass freely to invariant conull Borel
subsets of $X$. Freeness is not needed in this section and in \cref{sec:dbar}.
In the remaining sections the action is essentially free, and so we
assume there that it is free.

\subsection{Observers}
We equip $\D$ with the hyperbolic metric $2\abs{dz}/(1-\abs z^2)$ of
curvature $-1$, so that $G$ is the group of its orientation-preserving
isometries. Let $\sigma$ be the hyperbolic area measure, $\Lap$ the
hyperbolic Laplacian, and $k_\theta(z)=e^{i\theta}z$ the elements of the stabilizer $K$ of $0$.
The group $G$ is unimodular, and we normalize its Haar measure $\lambda$
so that $g\mapsto g0$ maps it to $\sigma$.

An element $g\in G$ is determined by the point $g0$ and the direction of
$g'(0)$. We think of a point $x\in X$ as an observer who stands in a
hyperbolic plane and faces some direction. The orbit of $x$ consists of
all observers in this plane, and $x$ uses the coordinates in which it
stands at $0$ and faces the positive real axis. In these coordinates,
$x$ sees the observer $g^{-1}x$ at the point $g0$ (\cref{fig:observers}).
If the action is not free, the same observer may be seen at several points.
Observers in the same $K$-orbit stand at the same point. Accordingly, a
$K$-invariant function $h\colon X\to\C$ gives a function on $\D$ for
every $x\in X$,
\begin{equation}\label{eq:chart}
 h_x(g0)=h(g^{-1}x),\qquad\text{and}\qquad h_{gx}=h_x\circ g^{-1}.
\end{equation}
For a $K$-invariant Borel set $S\subseteq X$ let
$S_x=\{g0:g^{-1}x\in S\}\subseteq\D$ be the set of points at which $x$
sees $S$. The set $S$ is \emph{orbitwise discrete} if $S_x$ is closed and
discrete in $\D$ for every $x\in X$. If the action is free, then for $x$ and
$y=g^{-1}x$ let $d(x,y)$ be the hyperbolic
distance between $0$ and $g0$. This is a pseudometric on every orbit, and
$d(x,y)=0$ if and only if $Kx=Ky$. We put $d(x,y)=\infty$ if $x$ and $y$
lie on different orbits.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[xshift=0.00cm]
\fill[elG!5] (0,0) circle (2.15);
\fill[elA!14] (-0.331,1.556) .. controls (-0.291,0.609) and (-0.593,-0.321) .. (-1.182,-1.064) .. controls (-0.322,-0.482) and (0.704,-0.194) .. (1.741,-0.245) .. controls (0.817,0.016) and (0.057,0.677) .. (-0.331,1.556) -- cycle;
\draw[elA!45,thin] (-0.394,2.114) .. controls (-0.273,1.465) and (-0.317,0.797) .. (-0.520,0.169) .. controls (-0.724,-0.458) and (-1.082,-1.025) .. (-1.561,-1.478);
\draw[elA!45,thin] (-1.627,-1.405) .. controls (-1.063,-0.918) and (-0.393,-0.569) .. (0.330,-0.386) .. controls (0.919,-0.237) and (1.530,-0.201) .. (2.132,-0.280);
\draw[elA!45,thin] (2.125,-0.328) .. controls (1.562,-0.241) and (1.032,-0.007) .. (0.590,0.352) .. controls (0.043,0.795) and (-0.344,1.405) .. (-0.512,2.088);
\draw[elG] (0,0) circle (2.15);
\draw[elG,line width=0.53pt,-{Stealth[length=3.8pt,width=3.1pt]}] (-0.180,1.020) .. controls (-0.206,0.836) and (-0.240,0.655) .. (-0.284,0.475);
\fill[elG] (-0.180,1.020) circle (1.23pt);
\draw[elG,line width=0.49pt,-{Stealth[length=3.4pt,width=2.7pt]}] (-1.175,0.359) .. controls (-1.103,0.485) and (-1.052,0.622) .. (-1.025,0.764);
\fill[elG] (-1.175,0.359) circle (1.15pt);
\draw[elG,line width=0.46pt,-{Stealth[length=3.0pt,width=2.4pt]}] (-0.683,-1.183) .. controls (-0.553,-1.206) and (-0.428,-1.252) .. (-0.315,-1.320);
\fill[elG] (-0.683,-1.183) circle (1.08pt);
\draw[elG,line width=0.49pt,-{Stealth[length=3.3pt,width=2.6pt]}] (0.940,-0.846) .. controls (0.966,-0.699) and (1.015,-0.557) .. (1.085,-0.426);
\fill[elG] (0.940,-0.846) circle (1.13pt);
\draw[elG,line width=0.43pt,-{Stealth[length=2.5pt,width=2.0pt]}] (1.512,0.053) .. controls (1.403,0.116) and (1.301,0.194) .. (1.212,0.284);
\fill[elG] (1.512,0.053) circle (0.99pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.9pt,width=1.6pt]}] (-1.035,1.325) .. controls (-1.008,1.226) and (-0.993,1.124) .. (-0.989,1.022);
\fill[elG] (-1.035,1.325) circle (0.87pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.9pt,width=1.6pt]}] (-1.580,-0.575) .. controls (-1.627,-0.518) and (-1.686,-0.471) .. (-1.752,-0.436);
\fill[elG] (-1.580,-0.575) circle (0.87pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (1.617,0.589) .. controls (1.605,0.659) and (1.608,0.731) .. (1.626,0.800);
\fill[elG] (1.617,0.589) circle (0.84pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (1.113,1.425) .. controls (1.041,1.412) and (0.966,1.414) .. (0.894,1.430);
\fill[elG] (1.113,1.425) circle (0.76pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (1.597,1.077) .. controls (1.617,1.041) and (1.647,1.011) .. (1.682,0.990);
\fill[elG] (1.597,1.077) circle (0.70pt);
\draw[elD,line width=0.90pt,-{Stealth[length=3.9pt,width=3.1pt]}] (0.942,0.790) .. controls (0.863,0.903) and (0.803,1.028) .. (0.764,1.160);
\fill[elD] (0.942,0.790) circle (1.56pt);
\draw[elM,line width=1.10pt,-{Stealth[length=5.8pt,width=4.6pt]}] (0.000,0.000) .. controls (0.209,0.000) and (0.418,0.000) .. (0.626,0.000);
\fill[elM] (0.000,0.000) circle (1.90pt);
\node[elM,anchor=north,inner sep=3.5pt] at (0.000,0.000) {$x$};
\node[elD,anchor=west,inner sep=3.5pt] at (0.942,0.790) {$y$};
\node[anchor=base] at (0.00,-2.65) {(a) seen by $x$};
\end{scope}
\begin{scope}[xshift=5.40cm]
\fill[elG!5] (0,0) circle (2.15);
\fill[elA!14] (1.103,1.266) .. controls (0.550,1.093) and (-0.037,1.413) .. (-0.191,1.972) .. controls (-0.217,1.246) and (-0.823,0.676) .. (-1.550,0.694) .. controls (-0.625,0.456) and (0.358,0.668) .. (1.103,1.266) -- cycle;
\draw[elA!45,thin] (1.521,1.519) .. controls (1.146,1.144) and (0.546,1.118) .. (0.139,1.458) .. controls (-0.065,1.630) and (-0.195,1.873) .. (-0.222,2.138);
\draw[elA!45,thin] (-0.196,2.141) .. controls (-0.166,1.819) and (-0.255,1.498) .. (-0.446,1.237) .. controls (-0.802,0.751) and (-1.441,0.565) .. (-2.001,0.785);
\draw[elA!45,thin] (-1.979,0.839) .. controls (-1.408,0.597) and (-0.776,0.536) .. (-0.168,0.664) .. controls (0.454,0.796) and (1.019,1.119) .. (1.447,1.590);
\draw[elG] (0,0) circle (2.15);
\draw[elG,line width=0.48pt,-{Stealth[length=3.2pt,width=2.6pt]}] (0.661,1.095) .. controls (0.522,1.125) and (0.390,1.178) .. (0.269,1.253);
\fill[elG] (0.661,1.095) circle (1.13pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (0.322,1.757) .. controls (0.379,1.712) and (0.445,1.680) .. (0.515,1.666);
\fill[elG] (0.322,1.757) circle (0.78pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (-0.337,1.867) .. controls (-0.379,1.838) and (-0.428,1.821) .. (-0.478,1.816);
\fill[elG] (-0.337,1.867) circle (0.70pt);
\draw[elG,line width=0.40pt,-{Stealth[length=2.2pt,width=1.7pt]}] (-0.945,1.316) .. controls (-0.933,1.206) and (-0.935,1.094) .. (-0.952,0.985);
\fill[elG] (-0.945,1.316) circle (0.92pt);
\draw[elG,line width=0.48pt,-{Stealth[length=3.2pt,width=2.6pt]}] (-1.226,0.379) .. controls (-1.069,0.337) and (-0.912,0.297) .. (-0.754,0.258);
\fill[elG] (-1.226,0.379) circle (1.12pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (0.822,1.706) .. controls (0.771,1.678) and (0.715,1.660) .. (0.657,1.652);
\fill[elG] (0.822,1.706) circle (0.70pt);
\draw[elG,line width=0.40pt,-{Stealth[length=1.8pt,width=1.6pt]}] (0.015,2.007) .. controls (0.038,2.015) and (0.059,2.027) .. (0.077,2.044);
\fill[elG] (0.015,2.007) circle (0.70pt);
\draw[elG,line width=0.50pt,-{Stealth[length=3.5pt,width=2.8pt]}] (-1.098,-0.467) .. controls (-1.014,-0.590) and (-0.951,-0.725) .. (-0.911,-0.867);
\fill[elG] (-1.098,-0.467) circle (1.16pt);
\draw[elG,line width=0.49pt,-{Stealth[length=3.4pt,width=2.7pt]}] (0.942,-0.776) .. controls (0.952,-0.620) and (0.985,-0.467) .. (1.040,-0.321);
\fill[elG] (0.942,-0.776) circle (1.15pt);
\draw[elG,line width=0.44pt,-{Stealth[length=2.7pt,width=2.2pt]}] (-0.437,-1.381) .. controls (-0.545,-1.347) and (-0.658,-1.334) .. (-0.771,-1.344);
\fill[elG] (-0.437,-1.381) circle (1.03pt);
\draw[elD,line width=1.10pt,-{Stealth[length=5.8pt,width=4.6pt]}] (-0.000,-0.000) .. controls (0.209,-0.000) and (0.418,-0.000) .. (0.626,-0.000);
\fill[elD] (-0.000,-0.000) circle (1.90pt);
\draw[elM,line width=0.90pt,-{Stealth[length=3.9pt,width=3.1pt]}] (-0.107,1.224) .. controls (-0.199,1.093) and (-0.307,0.973) .. (-0.428,0.868);
\fill[elM] (-0.107,1.224) circle (1.56pt);
\node[elM,anchor=south,inner sep=3.5pt] at (-0.107,1.224) {$x$};
\node[elD,anchor=north,inner sep=3.5pt] at (-0.000,-0.000) {$y$};
\node[anchor=base] at (0.00,-2.65) {(b) seen by $y$};
\end{scope}
\end{tikzpicture}
\caption{The same part of an orbit seen by two of its points. Every arrow
is a point of the orbit.}
\label{fig:observers}
\end{figure}

We say that a $K$-invariant Borel function $H\colon X\to\C$ is
\emph{orbitwise holomorphic} if $H_x$ is holomorphic for every $x\in X$.
Similarly, a Borel function $h\colon X\to\C$ is \emph{orbitwise
continuous}, $C^k$ or smooth if the function $g\mapsto h(g^{-1}x)$ on $G$
has this property for every $x\in X$.

\begin{lemma}[label=lem:dictionary]
The formulas $H(x)=\Phi(x)(0)$ and $\Phi(x)=H_x$ define a bijection
between equivariant Borel maps $\Phi\colon X\to\Hol(\D)$ and orbitwise
holomorphic Borel functions $H$ on $X$.
\end{lemma}

\begin{proof}
If $\Phi$ is equivariant, then $\Phi(x)(g0)=\Phi(g^{-1}x)(0)=H(g^{-1}x)$,
so $H$ is $K$-invariant and $\Phi(x)=H_x$. Conversely, $x\mapsto H_x$ is
equivariant by~\eqref{eq:chart}. It is Borel, because the Borel structure
of $\Hol(\D)$ is generated by the evaluations at points of $\D$.
\end{proof}

\subsection{Derivatives}
For an element $\xi$ of the Lie algebra of $G$ and an orbitwise $C^1$
function $h$ on $X$ put
\[
 (\xi h)(x)=\frac{\mathrm d}{\mathrm dt}\Big|_{t=0}h\bigl(\exp(-t\xi)x\bigr).
\]
This defines a representation of the Lie algebra on orbitwise smooth
functions. Let $\Theta$ be the generator of $k_\theta=\exp(\theta\Theta)$,
let $E_1$ be the generator of the unit-speed translation along the real
diameter of $\D$ in the positive direction, and let $E_2$ be its
rotation by the angle $\pi/2$. A computation with $2\times2$ matrices
gives
\begin{equation}\label{eq:brackets}
 [\Theta,E_1]=E_2,\qquad[\Theta,E_2]=-E_1,\qquad[E_1,E_2]=-\Theta .
\end{equation}
Thus $E_1h(x)$ and $E_2h(x)$ are the derivatives of $h$ as the observer
$x$ moves forward or to the left without turning. We combine them into
the operators
\[
 \partial=\tfrac12(E_1-iE_2)\qquad\text{and}\qquad\dbar=\tfrac12(E_1+iE_2).
\]
By~\eqref{eq:brackets},
\begin{equation}\label{eq:commutators}
 [\Theta,\partial]=i\partial,\qquad[\Theta,\dbar]=-i\dbar,\qquad
 [\dbar,\partial]=\tfrac i2\Theta .
\end{equation}
On the unit tangent bundle of a surface, $\partial$ and $\dbar$ are the
raising and lowering operators used by Gelfand and Fomin~\cite{GF} in
constant curvature and by Guillemin and Kazhdan~\cite{GK} in general.

Let $h$ be a $K$-invariant orbitwise $C^2$ function. At the origin of $\D$, the
hyperbolic Laplacian is the sum of the second derivatives along two
orthogonal geodesics. Therefore the function
\[
 \Lap h=(E_1^2+E_2^2)h=4\dbar\partial h
\]
is $K$-invariant and satisfies $(\Lap h)_x=\Lap(h_x)$. The function
$\dbar h$ need not be $K$-invariant. By the first formula
in~\eqref{eq:chart} and the chain rule,
\begin{equation}\label{eq:dbar-chart}
 \dbar h(g^{-1}x)=\tfrac12\,\overline{g'(0)}\;\frac{\partial h_x}{\partial\bar z}(g0),
\end{equation}
since a hyperbolic unit vector at $0$ has Euclidean length $\frac12$. In
particular, $h$ is orbitwise holomorphic if and only if $\dbar h=0$. We
say that a function $\omega$ on $X$ has \emph{weight one} if
$\omega(k_\theta x)=e^{i\theta}\omega(x)$ for all $\theta$ and $x$.
By~\eqref{eq:dbar-chart}, $\dbar h$ has weight one for every
$K$-invariant $h$, and for orbitwise $C^1$ functions of weight one
\begin{equation}\label{eq:weight}
 \Theta\omega=-i\omega .
\end{equation}
Functions of weight one play the role of $(0,1)$-forms on the orbits. If
$\alpha$ has weight one, then for every $x\in X$ there is a unique function
$\alpha_x$ on $\D$ such that
\[
 \alpha(g^{-1}x)=\tfrac12\,\overline{g'(0)}\;\alpha_x(g0)\qquad\text{for all }g\in G ,
\]
because both $\alpha(g^{-1}x)$ and $\overline{g'(0)}$ are multiplied by
$e^{-i\theta}$ if $g$ is replaced by $gk_\theta$. On the orbit of $x$, the function
$\alpha$ is the form $\alpha_x\dd\bar z$ written in the frames of the
observers. By~\eqref{eq:dbar-chart}, a $K$-invariant function $h$
satisfies $\dbar h=\alpha$ if and only if $\partial h_x/\partial\bar z=\alpha_x$ for every
$x\in X$.

\subsection{Integration}
Two consequences of the invariance of $\mu$ are used throughout. First,
if $h$ is orbitwise $C^1$ and both $h$ and $\xi h$ are integrable, then
\begin{equation}\label{eq:parts}
 \int_X\xi h\dd\mu=0 .
\end{equation}
Indeed, the integral of $h(\exp(-t\xi)x)-h(x)$ over $X$ vanishes for
every $t$, and by Fubini's theorem it equals $t\int_X\xi h\dd\mu$.
Second, for every Borel function $q\colon G\times X\to[0,\infty]$,
\begin{equation}\label{eq:fubini}
 \int_X\int_Gq(g,g^{-1}x)\dd\lambda(g)\dd\mu(x)
 =\int_X\int_Gq(g,x)\dd\lambda(g)\dd\mu(x).
\end{equation}
This is a form of the mass transport principle, which was used by
H\"aggstr\"om~\cite{Hag} in percolation theory and extended to the hyperbolic
plane by Benjamini and Schramm~\cite[Theorem~5.2]{BS}.
For example, let $N\subseteq X$ be a null set. Then for almost every $x$
we have $g^{-1}x\notin N$ for almost every $g\in G$, and the set of such
$x$ is invariant. Another example: an orbitwise discrete set $S$ is null. For
$q(g,x)=1_C(g)1_S(x)$, where $C\subseteq G$ is compact and
$\lambda(C)>0$, the left side of~\eqref{eq:fubini} vanishes because $S_x$
is countable, and the right side is $\lambda(C)\mu(S)$.

Several constructions below involve maxima, sums and choices over
countable subsets of orbits, or over countably many $K$-orbits in an
orbit. They lead to Borel objects by the Lusin--Novikov
theorem~\cite[Theorem~18.10]{K}. For the $K$-orbits in an orbitwise discrete
Borel set $S$, the theorem is applied to the set of all pairs $(x,z)\in X\times\D$
with $z\in S_x$. This set is Borel, because $z\in S_x$ means that
$g_z^{-1}x\in S$ for $g_z(w)=(w+z)/(1+\bar zw)$. We use this without further
mention.

As a first application we show that logarithmic integrability of
$\Phi(x)(0)$ forces $\Phi(x)$ to be a constant function for almost every
$x$. The statement parallels a theorem of Garnett~\cite{Ga} on foliations
with a harmonic measure, according to which an integrable function that is
harmonic along the leaves is constant on almost every leaf.

\begin{proposition}[label=prop:liouville]
If $\Phi\colon X\to\Hol(\D)$ is an equivariant Borel map
and
\[
 \int_X\log\bigl(1+\abs{\Phi(x)(0)}^2\bigr)\dd\mu(x)<\infty ,
\]
then $\Phi(x)$ is constant for almost every $x$.
\end{proposition}

\begin{proof}
For a holomorphic function $f$, the function $\log(1+\abs f^2)$ is
subharmonic, with Euclidean Laplacian $4\abs{f'}^2/(1+\abs f^2)^2$. The
function $h(x)=\log(1+\abs{\Phi(x)(0)}^2)$ is $K$-invariant, and
$h_x=\log(1+\abs{\Phi(x)}^2)$. For $0<\rho<1$ let $h^\rho(x)$ be the mean of
$h_x$ over the circle $\abs z=\rho$. Then $h^\rho\ge h$, and
$\int_Xh^\rho\dd\mu=\int_Xh\dd\mu<\infty$, because $h^\rho$ is an average
of translates of $h$ and $\mu$ is invariant. Hence $h^\rho=h$ almost
everywhere. So for almost every $x$ the subharmonic function $h_x$ has the
mean value property at $0$ for all rational $\rho$. This forces
$\Lap h_x=0$, that is, $\Phi(x)'=0$.
\end{proof}

For actions that are not free, all equivariant maps can have constant values. The
simplest example is $G/\Gamma$ with a discrete cocompact subgroup
$\Gamma$. It is the case $\tau=0$ of the following proposition, with a
one-point space $Y$. If $\tau\ne0$ and the action of $\Z$ on $Y$ is
free, then the stabilizers are the conjugates of $\ker\tau$, and they have
infinite covolume.

\begin{proposition}[label=prop:induced]
Let $\Gamma$ be a discrete cocompact subgroup of $G$, let
$\tau\colon\Gamma\to\Z$ be a homomorphism, and let $\Z$ act in a Borel way
on a standard probability space $(Y,\nu)$, preserving $\nu$. Let $X$ be the quotient of
$G\times Y$ by the right action
$(g,y)\gamma=(g\gamma,-\tau(\gamma)\cdot y)$ of $\Gamma$, with the action of $G$ by left
multiplication and the invariant probability measure obtained by restricting
$\lambda\times\nu$ to a fundamental domain of $\Gamma$ and normalizing. If $\Phi\colon X\to\Hol(\D)$ is an equivariant Borel
map, then $\Phi(x)$ is constant for almost every $x$.
\end{proposition}

\begin{proof}
Let $[g,y]\in X$ be the class of $(g,y)$, and let $F_y=\Phi([1,y])$. Since
$\Phi([g,y])=F_y\circ g^{-1}$, it suffices to show that $F_y$ is constant
for almost every $y$. For $\gamma\in\Gamma$ we have
$[\gamma,y]=[1,\tau(\gamma)\cdot y]$, and therefore
\begin{equation}\label{eq:induced}
 F_{\tau(\gamma)\cdot y}=F_y\circ\gamma^{-1}.
\end{equation}
Choose a compact set $C\subseteq\D$ with $\Gamma C=\D$, and let $M(y)$ be the
maximum of $\abs{F_y}$ on $C$. By~\eqref{eq:induced}, $M(\tau(\gamma)\cdot y)$ is
the maximum of $\abs{F_y}$ on $\gamma^{-1}C$. The action of $\Gamma$ on $\D$ is
proper, so only finitely many of the sets $\gamma^{-1}C$ meet a given compact
neighborhood of $C$. Let $k$ be the maximum of $\abs{\tau(\gamma)}$ for these
$\gamma$. If $M(y)\ge M(i\cdot y)$ for all $i\in\tau(\Gamma)$ with
$\abs i\le k$, then the maximum of $\abs{F_y}$ on the neighborhood is attained
at a point of $C$, and $F_y$ is constant by the maximum principle.

By~\eqref{eq:induced}, if $F_{n\cdot y}$ is constant for some
$n\in\tau(\Gamma)$, then so is $F_y$. Therefore it suffices to show that for almost every $y$
there is $n\in\tau(\Gamma)$ such that
\[
 M(n\cdot y)\ge M((n+i)\cdot y)\qquad\text{for all }i\in\tau(\Gamma)\text{ with }\abs i\le k .
\]
This is clear if the function $n\mapsto M(n\cdot y)$ attains its supremum on
$\tau(\Gamma)$. Otherwise there is a rational number $q$ such that
$M(i\cdot y)<q$ for all $i\in\tau(\Gamma)$ with $0\le i\le k$, and
$M(n\cdot y)\ge q$ for some $n\in\tau(\Gamma)$. By the Poincar\'e recurrence
theorem for a generator of $\tau(\Gamma)$, for almost every such $y$ there are
intervals of length $k$ arbitrarily far in both directions such that
$M(n\cdot y)<q$ for all $n\in\tau(\Gamma)$ in these intervals. Between two such intervals
the function $n\mapsto M(n\cdot y)$ has a maximum that is at least $q$, and a
point where it is attained has the required property.
\end{proof}

\section{The \texorpdfstring{$\dbar$}{d-bar}-equation}\label{sec:dbar}

In this section we solve the equation $\dbar u=\alpha$ along orbits for
functions $\alpha$ of weight one. The potential of the weight is allowed to
have logarithmic poles, which will be used for interpolation.

\begin{proposition}[label=thm:dbar]
Let $P\colon X\to[-\infty,\infty)$ be a $K$-invariant orbitwise
continuous Borel function such that $S=\{P=-\infty\}$ is orbitwise
discrete. Suppose that on $X\setminus S$ the function $P$ is orbitwise
$C^2$ and $\Lap P>2$. Let $\alpha$ be a Borel function of weight
one that is defined and orbitwise smooth on $X\setminus S$, so that
$\alpha_x$ is a smooth function on $\D\setminus S_x$, and suppose that
\[
 I=\int_{X}\frac{\abs\alpha^2}{\frac14\Lap P-\frac12}\,e^{-P}\dd\mu<\infty .
\]
Then there is a $K$-invariant Borel function $u\colon X\to\C$ with
$\int_X\abs u^2e^{-P}\dd\mu\le I$ such that for all $x$ in an invariant
conull Borel set the following holds: $\abs{u_x}^2e^{-P_x}$ is locally
integrable on $\D$, and $u_x$ agrees almost everywhere with a smooth
function $v_x$ on $\D\setminus S_x$ that satisfies
$\partial v_x/\partial\bar z=\alpha_x$.
\end{proposition}

Let $L^2_P$ be the space of functions on $X$ that are square integrable
with respect to $e^{-P}\mu$, and let $\norm{\,\cdot\,}_P$ be its norm. We write
\[
 \ip{h_1}{h_2}_P=\int_Xh_1\,\overline{h_2}\,e^{-P}\dd\mu
\]
whenever this integral converges absolutely, even if $h_1$ or $h_2$ does not
belong to $L^2_P$. Since orbitwise discrete sets are null, it does not matter that
some functions, such as $\alpha$ and $\Lap P$, are defined only outside $S$. We call an
orbitwise $C^2$ Borel function $\omega$ of weight one a \emph{test
function} if it vanishes near $S$ on every orbit, and if the functions
$\omega$ and $P$ and their derivatives along orbits of order at most two
are bounded on the set $\{\omega\ne0\}$. By continuity, the same bounds
hold on the closure of this set in every orbit, and $\omega$ vanishes near
all other points. In particular, test functions form a vector space.
By~\eqref{eq:parts}, the formal
adjoint of $\dbar$ in $L^2_P$ is the operator
\begin{equation}\label{eq:adjoint}
 \dadj\omega=-e^P\partial(e^{-P}\omega)=-\partial\omega+(\partial P)\omega,
 \qquad\text{that is,}\qquad
 \ip{\dbar h}{\omega}_P=\ip h{\dadj\omega}_P
\end{equation}
for all orbitwise $C^1$ functions $h$ and $\omega$ such that $\omega$
vanishes near $S$ and $h$, $\omega$, $P$ and their first derivatives are
bounded on $\{\omega\ne0\}$. If $\omega$ is a test function, then
$\dadj\omega$ is $K$-invariant by~\eqref{eq:commutators}
and~\eqref{eq:weight}.

The method rests on the following identity, which is the basic estimate
of H\"ormander's method in our setting; compare~\cite{OS,BSi}.

\begin{lemma}[label=lem:estimate]
Every test function $\omega$ satisfies
\[
 \norm{\dadj\omega}_P^2=\norm{\dbar\omega}_P^2
 +\int_X\bigl(\tfrac14\Lap P-\tfrac12\bigr)\abs\omega^2e^{-P}\dd\mu .
\]
\end{lemma}

\begin{proof}
The operators $\dbar$ and $\dadj$ satisfy
\[
 [\dbar,\dadj]\omega=-[\dbar,\partial]\omega+(\dbar\partial P)\,\omega
 =-\tfrac i2\Theta\omega+\tfrac14(\Lap P)\,\omega
 =\bigl(\tfrac14\Lap P-\tfrac12\bigr)\omega
\]
by~\eqref{eq:commutators} and~\eqref{eq:weight}. Using
\eqref{eq:adjoint} twice, we get
\[
 \norm{\dadj\omega}_P^2=\ip{\dbar\dadj\omega}{\omega}_P
 =\ip{\dadj\dbar\omega}{\omega}_P+\ip{[\dbar,\dadj]\omega}{\omega}_P
 =\norm{\dbar\omega}_P^2+\ip{[\dbar,\dadj]\omega}{\omega}_P . \qedhere
\]
\end{proof}

The term $-\frac12$ comes from the bracket $[E_1,E_2]=-\Theta$ and
reflects the curvature of the disk. It is the reason why the Laplacian of
$P$ has to be greater than $2$ and not merely positive.

\begin{proof}[Proof of \cref{thm:dbar}]
Let $\omega$ be a test function. By the Cauchy--Schwarz inequality and
\cref{lem:estimate}, the integral $\ip\omega\alpha_P$ converges absolutely, and
\[
 \abs{\ip\omega\alpha_P}^2
 \le I\int_X\bigl(\tfrac14\Lap P-\tfrac12\bigr)\abs\omega^2e^{-P}\dd\mu
 \le I\,\norm{\dadj\omega}_P^2 .
\]
Hence $\dadj\omega\mapsto\ip\omega\alpha_P$ is a well-defined linear
functional of norm at most $I^{1/2}$ on the space of all functions
$\dadj\omega$. By the Riesz representation
theorem, there is a function $u$ in the closure of
$\{\dadj\omega:\omega\text{ is a test function}\}$ in $L^2_P$ with
$\norm u_P^2\le I$ and
\begin{equation}\label{eq:weak}
 \ip u{\dadj\omega}_P=\ip\alpha\omega_P\qquad\text{for every test function }\omega .
\end{equation}
As a limit of $K$-invariant functions, $u$ can be chosen $K$-invariant
and Borel. By~\eqref{eq:fubini}, $\abs{u_x}^2e^{-P_x}$ is locally
integrable for almost every $x$. It remains to pass from~\eqref{eq:weak} to individual orbits. For this we
spread one test function on a disk over the whole space: every observer
$y$ from a set on which $P$ and $\alpha$ are under control contributes the same
function $\varphi$, in its own coordinates and with a coefficient $b(y)$.

Let $D$ be an open disk with compact closure in $\D$, and let
$\varphi$ be a smooth function with compact support in $D$. For $n\in\N$
let $X_n$ be the set of all $y\in X$ such that $S_y\cap D=\varnothing$ and
$\alpha_y$, $P_y$ and the derivatives of $P_y$ of order at most two are bounded by $n$ on
$D$. By continuity, it suffices to require these bounds on a countable
dense subset of $D$, so $X_n$ is Borel. For a bounded
Borel function $b$ on $X$ that vanishes outside $X_n$ put
\[
 \omega=e^P\eta,\qquad\text{where}\qquad
 \eta(x)=\int_Gb(gx)\,\overline{Q(g)}\dd\lambda(g)
 \quad\text{and}\quad Q(g)=\varphi(g0)\,g'(0).
\]
Then $\omega$ is a test function. Indeed, $\eta$ is orbitwise smooth and
bounded together with its derivatives, because $b$ is bounded and
$\supp\varphi$ is compact. It has weight one, because $\lambda$ is
invariant and $(gk_\theta)'(0)=e^{i\theta}g'(0)$. If $\eta(x)\ne0$, then
some $y\in X_n$ sees $x$ in the compact subset $\supp\varphi$ of $D$. So
$x$ sees no point of $S$ in a disk about $0$ that depends only on $\varphi$
and $D$, and $P$ and its
derivatives of order at most two at $x$ are bounded in terms of $n$ and
$\varphi$.

Since $e^{-P}\dadj\omega=-\partial\eta$, we can rewrite~\eqref{eq:weak} as
\[
 \int_X\bigl(u\,\overline{\partial\eta}+\alpha\,\overline\eta\bigr)\dd\mu=0 .
\]
To compute $\overline{\partial\eta}$, we first change variables. By the
invariance of $\lambda$,
\[
 \eta(\exp(-tE_j)x)=\int_Gb(gx)\,\overline{Q(g\exp(tE_j))}\dd\lambda(g).
\]
Now only the smooth function $Q$ with compact support depends on $t$, and we can
differentiate under the integral sign. Let $\dbar_GQ=\frac12(Q_1+iQ_2)$, where
$Q_j(g)$ is the derivative of $Q(g\exp(tE_j))$ at $t=0$. Then
$\overline{\partial\eta(x)}=\int_G\overline{b(gx)}\,\dbar_GQ(g)\dd\lambda(g)$, and a
direct computation gives
\begin{equation}\label{eq:test}
 \dbar_GQ(g)
 =\tfrac12\abs{g'(0)}^2\,\frac{\partial\varphi}{\partial\bar z}(g0)
 =\tfrac12(1-\abs{g0}^2)^2\,\frac{\partial\varphi}{\partial\bar z}(g0),
\end{equation}
because $g'(0)$ does not contribute: its derivatives in the
directions $E_1$ and $E_2$ are $\frac12g''(0)$ and $\frac i2g''(0)$. The
factor $(1-\abs{g0}^2)^2$ turns hyperbolic area into four times Euclidean
area. Similarly,
$\alpha(g^{-1}y)\,Q(g)=\frac12(1-\abs{g0}^2)^2\,(\alpha_y\varphi)(g0)$
by the definition of $\alpha_y$. With~\eqref{eq:fubini} we obtain
\begin{align*}
 0&=\int_X\int_G\overline{b(gx)}\,
 \bigl(u(x)\,\dbar_GQ(g)+\alpha(x)\,Q(g)\bigr)\dd\lambda(g)\dd\mu(x)\\
 &=2\int_{X_n}\overline{b(y)}\int_D\Bigl(u_y\,\frac{\partial\varphi}{\partial\bar z}+\alpha_y\,\varphi\Bigr)\dd\ell\dd\mu(y),
\end{align*}
where $\ell$ is the Lebesgue measure on $\D$. All integrals converge
absolutely, because $P_y$ and $\alpha_y$ are bounded on $D$ for $y\in X_n$ and
$u\in L^2_P$. The function $b$ is arbitrary,
so the inner integral vanishes for almost
every $y\in X_n$.

We apply this to all $n$, to all disks $D$ with rational centre and
radius, and, for each of these disks, to a countable set of functions
$\varphi\in C^\infty_c(D)$ that is dense in $C^1_c(D)$. For almost every $y$ we conclude that
$\partial u_y/\partial\bar z=\alpha_y$ in the sense of
distributions on every rational disk $D$ with
$\trimbar{3}{1}{D}\cap S_y=\varnothing$. This equation has a smooth solution on
$D$, and by Weyl's lemma the difference of $u_y$ and this solution agrees almost
everywhere with a holomorphic function. So $u_y$ agrees almost everywhere with a
smooth function $v_y$ on $\D\setminus S_y$ that satisfies
$\partial v_y/\partial\bar z=\alpha_y$. This
property of $y$ is expressed by countably many integrals, so it defines a
Borel set. The set is invariant, because $u_{gy}=u_y\circ g^{-1}$ and
$\alpha_{gy}\dd\bar z$ is the pullback of the form $\alpha_y\dd\bar z$ under $g^{-1}$.
\end{proof}

\section{A potential with large Laplacian}\label{sec:potential}

The aim of this section is to construct the potentials for
\cref{thm:dbar}. Interpolation on sets that are not uniformly discrete
requires potentials that dominate a given function.

\begin{proposition}[label=thm:potential]
After discarding an invariant null set, the following holds. For every
$K$-invariant orbitwise continuous Borel function
$f\colon X\to[0,\infty)$ there is a $K$-invariant orbitwise smooth Borel
function $P\colon X\to[0,\infty)$ such that
\[
 P\ge f\qquad\text{and}\qquad\Lap P\ge f .
\]
\end{proposition}

Even for $f=1$ such a function cannot be integrable together with its
derivatives, because~\eqref{eq:parts} would give $\int_X\Lap P\dd\mu=0$.
This is the phenomenon exhibited by Tsirelson~\cite{T}: the gradient of
$P$ along the orbits is a stationary vector field with positive
divergence.

\subsection{Markers and a forest}
For $r>0$ let $U_r=\{g\in G:d(0,g0)\le r\}$. This is a compact neighborhood
of the identity with $U_r^{-1}=U_r$ and $U_rU_s=U_{r+s}$. For two points $x$ and $y$ of one
orbit, $d(x,y)\le r$ means that $y\in U_rx$. By the formula for the
area of a hyperbolic disk,
\begin{equation}\label{eq:growth}
 \lambda(U_r)=4\pi\sinh^2(r/2)\ge\pi r^2 .
\end{equation}

The construction starts from a cross section of the action. Every Borel
action of a second countable locally compact group has one by a theorem of
Kechris~\cite[Corollary~1.2]{K92}. We use the
existence of a cross section in the form of~\cite[Theorem~2.4]{Sl}. For
the neighborhood $U_1$ of the identity, it gives a Borel cross
section $T$ that is maximal with the property that the sets $U_1t$ for
$t\in T$ are disjoint. In terms of $d$, this says the following.

\begin{theorem}[name={see \cite[Theorem~2.4]{Sl}},label=thm:markers]
There is a Borel set $T\subseteq X$ such that $d(s,t)>2$ for all distinct
points $s,t\in T$ of one orbit, and every $x\in X$ satisfies $d(x,t)\le2$
for some $t\in T$.
\end{theorem}

We fix such a set $T$ and call its points \emph{markers}. The measure $\mu$
induces a measure on $T$. The correspondence between invariant measures on
$X$ and on a cross section is described in~\cite[Section~4]{Sl}; see
also~\cite[Proposition~4.3]{KPV}. We need the following part of it. For a Borel
set $A\subseteq T$ put
\[
 \nu(A)=\frac{\mu(U_1A)}{\lambda(U_1)} .
\]
Since the sets $U_1t$ for $t\in T$ are disjoint, $\nu$ is a finite measure
on $T$. Let $\phi\colon A\to T$ be an injective Borel map such that
$\phi(t)\in Gt$ for all $t\in A$, and let $r>0$ be such that the sets
$U_r\phi(t)$ for $t\in A$ are disjoint. Then~\eqref{eq:fubini} for the
function
\[
 q(g,x)=\abs{\{t\in A:d(x,t)\le1\text{ and }d(gx,\phi(t))\le r\}}
\]
says that
\begin{equation}\label{eq:transport}
 \lambda(U_1)\,\mu(U_r\phi(A))=\lambda(U_r)\,\mu(U_1A).
\end{equation}
For $r=1$ this means that $\nu(\phi(A))=\nu(A)$. In other words, $\nu$ is
invariant under the orbit equivalence relation on $T$. If $\phi$ is the
identity, we get $\nu(A)=\mu(U_rA)/\lambda(U_r)$, and
therefore
\begin{equation}\label{eq:sparse}
 \nu(A)\le\frac1{\pi r^2}\qquad\text{if }d(s,t)>2r\text{ for all distinct }s,t\in A\text{ of one orbit}.
\end{equation}
Finally, if $\nu(N)=0$ for a Borel set $N\subseteq T$, then $\mu(GN)=0$, because
$G$ is covered by countably many translates of $U_1$.

The next theorem provides the forest: the edges join every marker $t$ to
its parent $\pa(t)$. Conley, Gaboriau, Marks and
Tucker-Drob~\cite[Theorem~2.6]{CGMT} proved that every locally finite
probability-measure-preserving graph of at least quadratic growth has a
one-ended spanning subforest almost everywhere. We follow their proof and
work directly with the distance $d$, using~\eqref{eq:sparse} in
place of the growth of the graph. Techniques for
constructing such forests in Borel graphs were developed earlier by
Conley, Marks and Tucker-Drob~\cite{CMT}.

\begin{theorem}[name={Conley--Gaboriau--Marks--Tucker-Drob},label=thm:forest]
After discarding an invariant null set, there is a Borel map
$\pa\colon T\to T$ such that for every marker $t$
\begin{enumerate}[label=(\arabic*)]
\item the \emph{parent} $\pa(t)\ne t$ lies on the orbit of $t$, and
 $d(t,\pa(t))\le5$;
\item there are only finitely many pairs $(s,j)$ with $s\in T$, $j\ge0$
 and $\pa^j(s)=t$.
\end{enumerate}
\end{theorem}

\begin{proof}
We choose sparser and sparser sets of markers $T=A_0,A_1,A_2,\ldots$ and
connect the points of $A_n$ to $A_{n+1}$ by routes. For
$n\ge1$ let $A_n\subseteq T$ be a Borel set that is maximal with the property that
$d(s,t)>2^n$ for all distinct $s,t\in A_n$ of one orbit. To find it, write $T$ as
a union of countably many Borel sets with this
property~\cite[Lemma~2.1]{Sl}. Go through these sets one after another, and
add to $A_n$ all their points that are at distance greater than $2^n$ from
the points chosen before. By maximality, every marker is within distance $2^n$ of a
point of $A_n$ on its orbit, and~\eqref{eq:sparse} gives $\nu(A_n)\le4^{1-n}/\pi$ for all $n\ge0$.

Fix $n\ge0$. For $t\in T$ let $L_n(t)$ be the least integer $k\ge0$ such
that $d(t,a)\le k$ for some $a\in A_{n+1}$. Thus $L_n(t)\le2^{n+1}$, and
$L_n(t)=0$ if and only if $t\in A_{n+1}$. If $k=L_n(t)>0$, then there is a
marker $s$ with $d(t,s)\le5$ and $L_n(s)<k$. Indeed, let
$d(t,a)\le k$ with $a\in A_{n+1}$. If $d(t,a)\le5$, we take $s=a$.
Otherwise, consider the point at distance $3$ from $t$ on the geodesic from
$t$ to $a$, and let $s$ be a marker within distance $2$ of it. Then
$d(t,s)\le5$ and $d(s,a)\le(k-3)+2=k-1$. So there is a Borel map
$\kappa_n\colon T\to T$ such that $\kappa_n(t)$ is a marker with these two
properties if $t\notin A_{n+1}$, and $\kappa_n(t)=t$ if $t\in A_{n+1}$.

The route of a marker $t\in A_n$ consists of
$t,\kappa_n(t),\kappa_n^2(t),\ldots$ It reaches $A_{n+1}$ after at most
$2^{n+1}$ steps and stays there. Let $E_n$ be the set of all markers on these
routes, that is, the union of the sets $\kappa_n^j(A_n)$ for
$0\le j\le2^{n+1}$. The map $\kappa_n^j$ is injective on a Borel subset of $A_n$ with the same
image. Hence $\nu(\kappa_n^j(A_n))\le\nu(A_n)$ by the invariance of $\nu$, and
\[
 \nu(E_n)\le(2^{n+1}+1)\,\nu(A_n)\le2^{n+2}\cdot\frac{4^{1-n}}\pi=\frac{16}\pi\,2^{-n} .
\]
By the Borel--Cantelli lemma, almost every marker belongs to only finitely
many of the sets $E_n$. After discarding an invariant null set, this holds
for every marker. Moreover, every marker belongs to $E_0$, because $A_0=T$. Let
$N(t)$ be the largest $n$ with $t\in E_n$, and put
$\pa(t)=\kappa_{N(t)}(t)$.

Let $t\in T$ and $n=N(t)$. Since $A_{n+1}\subseteq E_{n+1}$, we have
$t\notin A_{n+1}$. So $\pa(t)\ne t$, which proves (1), and
$L_n(\pa(t))<L_n(t)$. Moreover, $\pa(t)$ belongs to $E_n$, so
$N(\pa(t))\ge n$. We claim that the integer
\[
 h(t)=2^{N(t)+2}-L_{N(t)}(t)
\]
increases along the forest, that is, $h(\pa(t))>h(t)$. This is clear if
$N(\pa(t))=n$. Since $1\le L_{N(t)}(t)\le2^{N(t)+1}$ for every marker $t$, we have
$2^{N(t)+1}\le h(t)<2^{N(t)+2}$, and the claim follows also if $N(\pa(t))>n$.
Hence $\pa^j(s)=t$ implies that $j\le h(t)$ and $d(s,t)\le5h(t)$. There are only
finitely many such pairs $(s,j)$.
\end{proof}

\subsection{Construction of the potential}
We first describe a single bump. By Gauss's theorem, a radial function
$\psi$ on $\D$ satisfies
\begin{equation}\label{eq:gauss}
 \int_{\abs z_{h}<\rho}\Lap\psi\dd\sigma=2\pi\sinh(\rho)\,\psi'(\rho),
\end{equation}
where $\abs z_h=d(0,z)$ is the hyperbolic distance to the origin and
$\psi$ is viewed as a function of $\rho=\abs z_h$. If $\psi\ne0$ has compact
support, then the total integral of $\Lap\psi$ is zero, and $\Lap\psi$
has to be negative somewhere. We confine the negative part to a small
disk, the \emph{core} of the bump.

\begin{lemma}[label=lem:profile]
There are a radial function $\psi\in C_c^\infty(\D)$ and a constant
$\beta>0$ such that $\psi\ge0$ everywhere, $\psi\ge1$ for
$\abs z_h\le2$, and
\[
 \Lap\psi\ge-\beta\ \text{ for }\abs z_h<\tfrac12,\qquad
 \Lap\psi\ge1\ \text{ for }\tfrac12\le\abs z_h\le6,\qquad
 \Lap\psi\ge0\ \text{ for }\abs z_h>6 .
\]
\end{lemma}

\begin{proof}
Choose a smooth radial function $q$ with compact support and
$\int_\D q\dd\sigma=0$ that is negative on the disk $\abs z_h<\rho_0$ for
some $\rho_0<\frac12$, nonnegative outside it, and positive for
$\frac12\le\abs z_h\le6$.
Solving~\eqref{eq:gauss}, we find a radial function $\psi$ with
$\Lap\psi=q$ that vanishes near the boundary of $\D$. The left side
of~\eqref{eq:gauss} is nowhere positive, and it is negative for
$0<\rho\le6$. So $\psi$ is decreasing, nonnegative, and positive for
$\abs z_h\le2$. A large multiple of $\psi$ has all the required
properties.
\end{proof}

\begin{figure}[htbp]
\centering
\input{figures/charges.tex}
\caption{(a) A bump and its Laplacian, not to scale. (b) Schematically, the core of
every marker lies where the bump of its parent has Laplacian at least
$1$.}
\label{fig:charges}
\end{figure}

\begin{proof}[Proof of \cref{thm:potential}]
We put a multiple of the bump $\psi$ at every marker and choose the
coefficients so large that the positive part of the Laplacian of the bump at
$\pa(t)$ compensates for the negative part of the Laplacian of the bump at $t$
(\cref{fig:charges}). Let $M=\beta+1$, and let $f^*(s)$ be the maximum of
$f$ over the points at distance at most $2$ from a marker $s$. The function
$f^*$ is Borel, because $f$ is orbitwise continuous. Put
\[
 c(t)=\max\bigl\{M^jf^*(s):s\in T,\ j\ge0,\ \pa^j(s)=t\bigr\}.
\]
The maximum is finite by \cref{thm:forest}(2), and
\[
 c(t)\ge f^*(t),\qquad c(\pa(t))\ge M\,c(t).
\]
Viewing $\psi$ as a function of the distance to the origin, we define
\[
 P(x)=\sum_tc(t)\,\psi(d(x,t)),
\]
where the sum is over all markers in the orbit of $x$. Markers are
separated and $\psi$ has compact support, so the sum is locally finite
along orbits, and $P$ is orbitwise smooth. It is clearly $K$-invariant
and Borel.

Let $x\in X$, and let $t$ be a marker with $d(x,t)\le2$. Then
$P(x)\ge c(t)\ge f^*(t)\ge f(x)$. To estimate $\Lap P(x)$, suppose first
that $d(x,t)<\frac12$ for some marker $t$. This marker is unique, so all
other terms in the sum for $\Lap P(x)$ are nonnegative. Since
$2<d(t,\pa(t))\le5$, the distance from $x$ to $\pa(t)$ is between $1$ and
$6$. Hence
\[
 \Lap P(x)\ge-\beta c(t)+c(\pa(t))\ge c(t)\ge f(x).
\]
Suppose now that there is no such marker. Then all terms are nonnegative,
and the term of a marker $t$ with $d(x,t)\le2$ is at least
$c(t)\ge f(x)$.
\end{proof}

\section{Interpolation}\label{sec:interpolation}

We now combine the two previous sections. A function $A$ with the
prescribed expansions at the points of $S$ is easy to write down, and it
can be chosen smooth outside $S$. Its correction $u$ must not change the
expansions. This is achieved by adding to the potential a
logarithmic pole at every point of $S$, a device that goes back to
Bombieri~\cite{Bo}.

\begin{theorem}[store=interpolation,label=thm:interpolation]
Let $G$ act on a standard probability space $(X,\mu)$ in an essentially
free way, preserving $\mu$. Let $S\subseteq X$ be a $K$-invariant
orbitwise discrete Borel set, let $m\colon S\to\{1,2,\ldots\}$ be a
$K$-invariant Borel function, and let $p\colon S\to\C[w,w^{-1}]$ be a
Borel map such that $p(kx)=p(x)\circ k^{-1}$
for all $k\in K$ and $x\in S$. Then there are an invariant conull Borel
set $X_0\subseteq X$ and an equivariant Borel map
$\Phi\colon X_0\to\Mer(\D)$ such that
\[
 \Phi(x)(w)=p(x)(w)+O(w^{m(x)})\quad\text{as }w\to0,\qquad\text{for every }x\in S\cap X_0 ,
\]
and $\Phi(x)$ has no pole at $0$ for $x\in X_0\setminus S$. In particular, if
$p(x)$ is a polynomial for every $x\in S$, then $\Phi$ takes values in
$\Hol(\D)$.
\end{theorem}

\begin{proof}
For $s\in S$ let $\varepsilon(s)$ be the minimum of $1$ and half the
distance from $s$ to $S\setminus Ks$ in the orbit of $s$, with the
distance to the empty set taken to be $+\infty$. Since $S$ is orbitwise
discrete, this gives a positive $K$-invariant Borel function on $S$. The sets
$B_s=\{x:d(x,s)<\varepsilon(s)\}$ and $B_{s'}$ are equal if $Ks=Ks'$ and
disjoint otherwise. Along every orbit, the distinct sets among them form a
locally finite family. Fix a smooth function
$\chi\colon[0,\infty)\to[0,1]$ that equals $1$ on $[0,\frac12]$ and
vanishes on $[\frac34,\infty)$. Define $\Lambda$ and $A$ on $B_s\setminus Ks$ by
\[
 \Lambda(x)=\chi\Bigl(\frac{d(x,s)}{\varepsilon(s)}\Bigr)\,m(s)\log\abs w^2,\qquad
 A(x)=\chi\Bigl(\frac{d(x,s)}{\varepsilon(s)}\Bigr)\,p(s)(w),
\]
where $w\in\D$ is the point at which $s$ sees $x$, and put
$\Lambda=A=0$ outside all sets $B_s$. If $s$ is replaced by $ks$, then
$w$ is replaced by $kw$, so $\Lambda$ and $A$ are well defined by the
assumptions on $m$ and $p$. They are $K$-invariant Borel functions on $X\setminus S$, they are
orbitwise smooth, and $\Lambda\le0$. On $S$ we put $\Lambda=-\infty$. For every
$s\in S$ and all $w\in\D$ with $0<d(0,w)<\frac12\varepsilon(s)$ we have
\begin{equation}\label{eq:near-s}
 \Lambda_s(w)=m(s)\log\abs w^2\qquad\text{and}\qquad A_s(w)=p(s)(w).
\end{equation}

Let $\alpha=\dbar A$. This is a function of weight one on $X\setminus S$
with $\alpha_x=\partial A_x/\partial\bar z$.
By~\eqref{eq:near-s}, for every $x\in X$ the functions $\Lap\Lambda_x$
and $\alpha_x$ vanish in a punctured neighborhood of each point of $S_x$.
Thus the function
\[
 f=6+\abs{\Lap\Lambda}+\abs{\alpha}^2e^{-\Lambda}
\]
on $X\setminus S$ becomes an orbitwise continuous function on $X$ if we put $f=6$ on $S$. Let $P_f$ be the
potential provided by \cref{thm:potential}, and put $P=P_f+\Lambda$. Then
$P=-\infty$ exactly on $S$, and outside $S$
\[
 \tfrac14\Lap P-\tfrac12\ge\tfrac14(f+\Lap\Lambda)-\tfrac12\ge1,\qquad
 \abs{\alpha}^2e^{-P}\le f e^{-P_f}\le P_fe^{-P_f}\le1 .
\]
Thus \cref{thm:dbar} applies. It gives a function $u$, an invariant
conull Borel set $X_0$, and functions $v_x$ for $x\in X_0$. They satisfy
$v_{gx}=v_x\circ g^{-1}$, because $u_{gx}=u_x\circ g^{-1}$ and
$v_x$ is continuous. Put
\[
 \Phi(x)=A_x-v_x .
\]
This function is holomorphic on $\D\setminus S_x$, and
$\Phi(gx)=\Phi(x)\circ g^{-1}$.

Let $s\in S\cap X_0$. By~\eqref{eq:near-s}, $v_s$ is holomorphic in a
punctured neighborhood of $0$. Since $P_f$ is bounded near $s$ and
$\abs{u_s}^2e^{-P_s}$ is locally integrable,
$\abs{v_s}^2\abs w^{-2m(s)}$ is integrable near $0$. The Laurent
series of $v_s$ now shows that $v_s$ extends holomorphically to $0$ and
$v_s(w)=O(w^{m(s)})$. Together with~\eqref{eq:near-s} this gives the required
expansion of $\Phi(s)$ at $0$. If $x\in X_0$ sees $s$ at the point $g0$,
where $s=g^{-1}x$, then $\Phi(x)=\Phi(s)\circ g^{-1}$ has at most a pole at $g0$.
Hence $\Phi(x)\in\Mer(\D)$ for every $x\in X_0$, with all poles in $S_x$.

It remains to show that $\Phi$ is Borel. Since $\Phi(x)(g0)=\Phi(g^{-1}x)(0)$,
it suffices to consider the function $x\mapsto\Phi(x)(0)$. On $S\cap X_0$ it equals
$p(x)(0)$, a point of the Riemann sphere, because $m(x)\ge1$. For $x\in X_0\setminus S$ we have
$\Phi(x)(0)=A(x)-v_x(0)$, and $v_x(0)$ is the limit of the averages of $u_x$ over the disks
of radius $1/n$ about $0$. These averages are Borel functions of $x$.
\end{proof}

The case $S=\varnothing$ of this argument solves the $\dbar$-equation for
an arbitrary smooth right-hand side. For free Borel actions of $\C$ this
can be done without discarding a null
set~\cite[Theorem~4.10 and Section~5.10]{SSW}.

\begin{proposition}[label=prop:solve]
Let $G$ act on a standard probability space $(X,\mu)$ in an essentially
free way, preserving $\mu$, and let $\alpha\colon X\to\C$ be an orbitwise
smooth Borel function of weight one. After discarding an invariant null set,
there is a $K$-invariant orbitwise smooth Borel function
$v\colon X\to\C$ such that $\dbar v=\alpha$.
\end{proposition}

\begin{proof}
Let $P$ be the potential provided by \cref{thm:potential} for the function
$f=6+\abs\alpha^2$. Then $\frac14\Lap P-\frac12\ge1$ and
$\abs\alpha^2e^{-P}\le Pe^{-P}\le1$. So \cref{thm:dbar} applies with
$S=\varnothing$. As in the previous proof, we discard an invariant null set and get
smooth functions $v_x$ on $\D$ with $v_{gx}=v_x\circ g^{-1}$ and
$\partial v_x/\partial\bar z=\alpha_x$, and $v(x)=v_x(0)$ is a Borel
function of $x$. It is $K$-invariant, the functions defined by $v$ as
in~\eqref{eq:chart} are the given functions $v_x$, and hence $\dbar v=\alpha$.
\end{proof}

\begin{remark}[label=rem:free]
In the proofs of \cref{thm:interpolation,prop:solve}, essential freeness is needed only for
the construction of potentials in \cref{thm:potential}. Both results hold
for every probability-measure-preserving action of $G$ that satisfies the
conclusion of \cref{thm:potential}. If the action is not free, one has to
define $\Lambda_x$ and $A_x$ directly on $\D$, using disks about the points of $S_x$.
\end{remark}

\begin{remark}[label=rem:plane]
The method applies to essentially free probability-measure-preserving
actions of $\C$ as well. The group $K$ is then trivial, and $\partial$ and $\dbar$
commute, so the term $-\frac12$ in \cref{lem:estimate} is absent. The
growth of disks enters only through the inequality
in~\eqref{eq:growth}, which is an equality in the plane. In this way one obtains
the analogue of \cref{thm:interpolation} for $\C$ and another proof of the
theorem of Weiss~\cite{W}.
\end{remark}

\section{Injectivity}\label{sec:injectivity}

In this section we prove the main theorem.

\begin{theorem}[store=main,label=thm:main]
Let $G$ act on a standard probability space $(X,\mu)$ in an essentially
free way, preserving $\mu$. There are an invariant conull Borel set
$X_0\subseteq X$ and an injective equivariant Borel map
$\Phi\colon X_0\to\Hol(\D)$.
\end{theorem}

Let $T$ be the set of markers from \cref{thm:markers}. As in~\cite{DS}, where the critical points of an entire function form a
separating cross section, we construct $\Phi$ so that an observer $x$ sees
the markers exactly at the multiple zeros of $\Phi(x)$. The coefficients
of $w^2$ and $w^3$ of $\Phi(t)$ at a marker $t$ then identify $t$ and the
direction in which it faces. Interpolation creates a multiple zero at every marker, but it does
not exclude others. These are removed by a generic perturbation.

\begin{proof}
Fix an injective Borel function $a\colon T\to(0,\infty)$. Since markers are
separated and the action is free, $KT$ is orbitwise discrete, and every point
of $KT$ is $kt$ for a unique $k\in K$ and a unique $t\in T$. So a Borel map $p$ on $T$ extends to $KT$
by $p(kt)=p(t)\circ k^{-1}$, as \cref{thm:interpolation} requires.

By \cref{thm:interpolation} with $m=2$ and $p(t)(w)=w$ for $t\in T$, after
discarding an invariant null set there
is an equivariant Borel map $V\colon X\to\Hol(\D)$ such that $V(t)$ has a
simple zero at $0$ for every $t\in T$. Every orbit contains a marker, so
no $V(x)$ vanishes identically. Hence the $K$-invariant set
$Z=\{x\in X:V(x)(0)=0\}$ is orbitwise discrete. It contains $T$. We apply
\cref{thm:interpolation} again, now to the set $Z$ and $m=4$, and obtain,
after discarding another invariant null set, an equivariant Borel map
$F\colon X\to\Hol(\D)$ such that
\begin{equation}\label{eq:jets}
 F(t)(w)=a(t)w^2+w^3+O(w^4)\ \text{ for }t\in T,\qquad
 F(x)(w)=1+O(w^4)\ \text{ for }x\in Z\setminus KT .
\end{equation}
For $c\in\C$ let $\Phi_c=F+cV^4$. This map is equivariant, and it
satisfies~\eqref{eq:jets} as well.

\emph{Claim.} For every $x\in X$ and all but countably many $c\in\C$, the
multiple zeros of $\Phi_c(x)$ are exactly the points at which $x$ sees
markers.

Put $f=F(x)$ and $h=V(x)^4$. By~\eqref{eq:jets} and equivariance,
$f+ch$ has a double zero wherever $x$ sees a marker, and it equals $1$ at
all other zeros of $h$. Suppose that $f+ch$ has a multiple zero at a
point $z$ with $h(z)\ne0$. Then $f+ch$ and $f'+ch'$ vanish at $z$, so $z$ is a
zero of $f'h-fh'$, and $c=-f(z)/h(z)$. The function $f'h-fh'$ does not vanish
identically, because $f/h$ is not constant: where $x$ sees a marker, $f$ has a zero of order
two and $h$ has a zero of order four. So $f'h-fh'$ has only countably many
zeros, and the claim follows.

Let $B$ be the set of all pairs $(x,c)\in X\times\C$ for which
$\Phi_c(x)$ has a multiple zero at a point where $x$ sees no marker. This
set is Borel by the Lusin--Novikov theorem, because $\Phi_c(x)$ never
vanishes identically and so has only countably many zeros. By the claim
and Fubini's theorem, there is $c\in\C$ such that $(x,c)\notin B$ for
almost every $x$. The set $X_0$ of these $x$ is invariant. We claim that
$\Phi=\Phi_c$ is injective on $X_0$.

Let $\Phi(x)=\Phi(y)$, and let $t=gx$ be a marker in the orbit of $x$.
Then $x$ sees $t$ at the point $g^{-1}0$, which is a multiple zero of
$\Phi(x)=\Phi(y)$. Hence $y$ sees a marker $t'$ at the same point. This
means that $t'=kgy$ for some $k\in K$. Therefore
\[
 \Phi(t')=\Phi(y)\circ(kg)^{-1}=\Phi(x)\circ g^{-1}\circ k^{-1}=\Phi(t)\circ k^{-1}.
\]
Let $k=k_\theta$. Comparing the coefficients of $w^2$ and $w^3$
in~\eqref{eq:jets}, we get $a(t')=a(t)e^{-2i\theta}$ and
$1=e^{-3i\theta}$. Since $a$ is positive, the first equality gives
$a(t')=a(t)$ and $e^{2i\theta}=1$. So $t'=t$, and $k=1$. Thus
$gx=t=gy$, and $x=y$.
\end{proof}

\end{document}